\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Sum-Avoiding Subsets and a Problem of Erd\H{o}s and Moser}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\rsum}{\mathbin{\widehat{+}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\greenpaper}{\href{https://people.maths.ox.ac.uk/greenbj/papers/open-problems.pdf}{\emph{100 open problems}}}
\title{Sum-Avoiding Subsets and a Problem of Erd\H{o}s and Moser}
\author{Samuel Korsky}
\date{December 27, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent For some absolute $c>0$ and all sufficiently large $n$, every set $A$ of $n$ integers contains a subset of size at least $\exp(c(\log\log n)^2)$ in which the sum of any two distinct elements lies outside $A$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $A$ be a finite set of integers. We say that $S\subseteq A$ is \emph{sum-avoiding in $A$} if $(S\rsum S)\cap A=\varnothing$, where
\[
S\rsum S=\{s+t:s,t\in S,\ s\ne t\}.
\]
Write $M(A)$ for the largest size of such a set and put $m(n)=\min_{|A|=n}M(A)$. Erd\H{o}s and Moser asked how fast $m(n)$ grows.

\begin{theorem}\label{thm:main}
There is an absolute constant $c>0$ such that for all sufficiently large $n$,
\[
m(n)\ge \exp\!\big(c(\log\log n)^2\big).
\]
\end{theorem}

When $A=\{1,\ldots,n\}$ we can take all the elements greater than $n/2$. Can we always take a positive proportion of $A$? A closely related result of Erd\H{o}s~\cite{erdos} says that from any $n$ nonzero integers one can choose at least $n/3$ whose pairwise sums lie outside the chosen set. Here the sums must lie outside the whole of $A$. The restriction to distinct summands is also essential. If $A=\{1,2,4,\ldots,2^{n-1}\}$ and we also forbid doubles, we can keep only the largest element.

In 1965, Erd\H{o}s~\cite[p.~187]{erdos} described joint work with Moser in which they showed that $m(n)\to\infty$. He attributed the bound $m(n)\gg\log n$ to a remark of Klarner. The original question concerned real numbers. As Choi~\cite{choi} observed, the two versions are equivalent. Indeed, choosing a basis for the rational span of $A$ and clearing denominators gives a set of integer vectors. Map each vector $(a_0,\ldots,a_s)$ to $a_0+a_1N+\cdots+a_sN^s$. For $N$ sufficiently large the map is injective and preserves the relations $a+b=c$ in both directions, since each nonzero polynomial arising from a difference $a-b$ or $a+b-c$ has only finitely many roots.

Choi~\cite{choi} proved that $m(n)\le n^{2/5+o(1)}$, and Baltz, Schoen and Srivastav~\cite{bss} improved this to $O((n\log n)^{2/5})$. In 2005, Ruzsa~\cite{ruzsa} gave a construction showing that for some absolute $C>0$,
\[
m(n)\le \exp\!\big(C\sqrt{\log n}\big).
\]
In particular, $m(n)$ grows more slowly than every fixed positive power of $n$.

In the other direction, Choi's greedy argument gives $m(n)\ge\log_2 n-O(1)$, and Ruzsa's refinement gives $m(n)\ge2\log_3 n-O(1)$. The first proof that $m(n)/\log n\to\infty$ was given by Sudakov, Szemer\'edi and Vu~\cite{ssv}. A key step in their proof was to find $k$ distinct integers together with all their pairwise midpoints in a dense set of integers. Such a collection is called a \emph{$k$-configuration}.

To see the connection, put $B=\{b\in A:2b\notin A\}$. If $x_1,\ldots,x_k$ and their pairwise midpoints all belong to $B$, then $\{x_1,\ldots,x_k\}$ is sum-avoiding in $A$. Indeed, each sum $x_i+x_j$ with $i\ne j$ is twice an element of $B$. Dousse~\cite{dousse} and Shao~\cite{shao} obtained successively stronger bounds for finding $k$-configurations, the latter giving
\[
m(n)\ge (\log n)(\log\log n)^{1/2-o(1)}.
\]

Sanders~\cite{sanders} proved that $m(n)\ge(\log n)^{1+\eta}$ for some absolute $\eta>0$ by an argument that bypasses the problem of finding $k$-configurations. Drawing on the work of Kelley and Meka~\cite{km} on three-term arithmetic progressions, Beker~\cite{beker} obtained new bounds for $k$-configurations which give the same conclusion for every fixed $\eta<1/68$. A recent preprint of Zhi~\cite{zhi} extends this range to $\eta<1/36$.

In his list of open problems, Green~\cite[Problem~2]{green} asks whether one can always take $|S|\ge(\log n)^{100}$ for sufficiently large $n$. Since $\exp(c(\log\log n)^2)=(\log n)^{c\log\log n}$, Theorem~\ref{thm:main} gives this for every fixed exponent in place of $100$. It remains open whether $m(n)\ge\exp((\log n)^\eta)$ for some $\eta>0$.

In our proof, midpoints arise from the powers of two dividing the elements of $A$. Write each positive element as $2^iu$ with $u$ odd and label $u$ by the largest $i$ for which $2^iu\in A$. Suppose that $u$ and $v$ have the same label $i$ and are congruent modulo four. Then their midpoint is odd, and the identity
\[
2^iu+2^iv=2^{i+1}\left(\frac{u+v}{2}\right)
\]
shows that the sum can belong to $A$ only if the midpoint has a higher label. This leads to the graph in Section~\ref{sec:graph}.

The main step is to find several regions in which we can solve a smaller instance of the problem. We arrange that each point in a later region rules out very few points in each earlier region. We can then choose the sets in reverse order, deleting the points ruled out by our previous choices. The induction in Section~\ref{sec:induction} gives a factor of $r$ at each of $d$ steps, where both $d$ and $\log r$ have order $\log\log n$. This is where the square in the exponent comes from.

\section{An ordered midpoint graph}
\label{sec:graph}

Let $G$ be a finite abelian group of odd order, so that every pair of elements has a unique midpoint. Let $H\subseteq G$ and assign each element of $H$ an integer label $f(u)$. We also allow a set $E\subseteq G$ of forbidden midpoints. Join two distinct points $u,v\in H$ if for some $i$,
\[
f(u)=f(v)=i\qquad\text{and}\qquad \frac{u+v}{2}\in E\cup\{w\in H:f(w)>i\}.
\]
Write $b(H,E)$ for the independence number of this graph, leaving the labelling implicit.

There are no edges between distinct labels, so the independence numbers of the individual label classes add. Deleting the lowest label class leaves the graph on the remaining vertices unchanged. More generally, if we delete an arbitrary set $Z$ of vertices and add $Z$ to $E$, we retain every old edge between the remaining vertices. We will use this observation each time we restrict our choice of vertices.

\begin{proposition}\label{prop:graph}
Let $d$ be a sufficiently large integer and put $r=10^{d+2}$. Suppose that $\log|G|\ge r^{50}$ and $|H|\ge |G|/4$. Then for every labelling of $H$ we have $b(H,\varnothing)\ge r^d$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:graph}]
Let $|A|=n$ and put $k=M(A)$. We may assume $k\le n^{1/4}$. After replacing $A$ by $-A$ if necessary, the set $Y$ of positive elements of $A$ has size at least $(n-1)/2$. Every sum-avoiding set in $Y$ is sum-avoiding in $A$.

Partition $Y$ according to the exact power of two dividing each element. The largest elements of the classes form a sum-avoiding set in $Y$. Indeed, the sum of two of them has the smaller of their two $2$-adic valuations and exceeds the largest element of that class. Thus there are at most $k$ classes. Each odd part occurs at most once in each class, so the set $T$ of odd parts satisfies
\[
|T|\ge \frac{n-1}{2k}.
\]
For $u\in T$ put $f(u)=\max\{i:2^iu\in Y\}$.

We now place the elements of $T$ in a cyclic group of comparable size. Put $m=2|T|-1$ and, for $\theta$ chosen uniformly in $[0,1]$, send $u$ to the residue of $\ell(u)=\lfloor m\theta u\rfloor$ modulo $m$. Two distinct elements $u,v$ have the same image only if $\theta(u-v)$ is within $1/m$ of an integer. This has probability at most $2/m$. The expected number of colliding pairs is therefore at most $|T|(|T|-1)/m<|T|/2$. Deleting one element from each colliding pair suffices to make the map injective. Thus we can fix $\theta$ for which the image $H\subseteq\Z/m\Z$ has size at least $|T|/2>m/4$. At each occupied residue keep a representative of highest label and give the residue that label.

Consider an independent set of residues of a single label $i$. Keep those representatives with the most frequent value of $(u\bmod 4,\ell(u)\bmod 2)$, losing a factor of at most four. Suppose that two distinct remaining representatives $u,v$ satisfy $2^iu+2^iv\in Y$. Then $w=(u+v)/2$ is odd, so $w\in T$ and $f(w)\ge i+1$. Moreover,
\[
\ell(w)=\left\lfloor\frac{m\theta u+m\theta v}{2}\right\rfloor=\frac{\ell(u)+\ell(v)}{2},
\]
since the two integer parts have the same parity. Thus the midpoint residue has label at least $i+1$, contradicting independence.

It follows that the retained elements $2^iu$ form a sum-avoiding set in $Y$. Hence each of at most $k$ labels contributes at most $4k$ to the independence number. Taking $d$ maximal with $r^{50}\le\log m$, Proposition~\ref{prop:graph} gives
\[
4k^2\ge b(H,\varnothing)\ge r^d.
\]
Since $m>n^{1/2}$ for large $n$, we have $d\gg\log\log n$. Consequently $\log k\gg d\log r\gg(\log\log n)^2$.
\end{proof}

\section{The induction}
\label{sec:induction}

Fix $d,r$ and $G$ as in Proposition~\ref{prop:graph}. We allow $H$, its labelling and $E$ to vary. Put
\[
K=2^r,\qquad \eps=K^{-r^2}.
\]
We will use $K$ as a convenient upper bound for $r^d$. The errors of size $\eps$ will be negligible compared with $K^{-Cr}$ for any fixed $C$. All logarithms without a subscript are natural. Variables sampled from finite sets are uniform and independent unless otherwise indicated.

For a nonempty set $P\subseteq G$ write $\mu_P$ for the uniform probability measure on $P$ and $d_P(A)=|A\cap P|/|P|$. The sets $P$ in the induction will be translates of regular Bohr sets. We recall the definition from Schoen and Sisask~\cite[\S4]{ss}. For a nonempty set $\Gamma$ of characters of $G$ and $\rho>0$, put
\[
B=B(\Gamma,\rho)=\{x\in G:|1-\gamma(x)|\le\rho\text{ for all }\gamma\in\Gamma\},\qquad B_s=B(\Gamma,s\rho).
\]
We say that $B$ is \emph{regular} if $\big||B_{1+s}|/|B|-1\big|\le12|\Gamma||s|$ for $|s|\le1/(12|\Gamma|)$. We call a translate $P=a+B$ of a regular Bohr set of radius $\rho\le1$ a \emph{region} and put
\[
\lambda(P)=|\Gamma|+\log(1/\rho).
\]
We keep track of the defining characters and radius even if a region has several representations. The only size estimate needed in the induction is that if $\lambda(P)\le r^{20}$, then
\begin{equation}\label{eq:size}
|P|\ge(\rho/8)^{|\Gamma|}|G|\ge \exp(r^{50}-2r^{40})>\eps^{-10},
\end{equation}
by the usual bound for Bohr sets~\cite[Lemma~4.2]{ss}.

We want to pass to smaller regions on which several sets have predictable densities. Call a random region $Q$ a \emph{refinement} of $P$ if
\[
\lambda(Q)\le\lambda(P)+r^{12}\qquad\text{and}\qquad \big\|\E[\mu_Q]-\mu_P\big\|_1\le10\eps.
\]
Here the norm is the sum of the absolute values of the point masses. Thus choosing $Q$ and then a uniform point of $Q$ gives nearly the uniform distribution on $P$. We say that $A$ is \emph{stable on $P$} if for every refinement $Q$,
\[
\E\left[|d_Q(A)-d_P(A)|\right]\le 10^{-4}d_P(A).
\]

We use two lemmas. The first allows us to ensure stability while keeping the density of forbidden midpoints small. We prove it in Section~\ref{sec:stability}.

\begin{lemma}\label{lem:stability}
Let $P$ be a region with $\lambda(P)\le r^{19}$, let $K^{-r}\le\delta\le K^{-1}$ and suppose that
\[
d_P(H)\ge\delta^3,\qquad d_P(E)\le\delta d_P(H).
\]
Given $1\le m\le2r$ subsets $A_1,\ldots,A_m$ of $H$, there is a region $Q$ with $\lambda(Q)\le\lambda(P)+r^{16}$ such that
\[
d_Q(H)\ge\delta^5,\qquad d_Q(E)\le K\delta d_Q(H).
\]
Moreover, $A_j$ is stable on $Q$ whenever $d_Q(A_j)\ge\delta d_Q(H)$.
\end{lemma}

The second lemma gives us the $r$ regions that we need for the induction. The set $F$ will contain the midpoints of all edges under consideration. The set $E$ will consist of the midpoints we must continue to forbid even after we restrict the vertex set. We prove the lemma in Section~\ref{sec:regions}.

\begin{lemma}\label{lem:regions}
Let $P$ be a region with $\lambda(P)\le r^{19}$ and suppose that $A$ is stable on $P$. Write $\alpha=d_P(A)$ and $\tau=d_P(F)$, where $\alpha\ge K^{-9r}$ and $\tau\le2\alpha$. Suppose that among any $K+1$ distinct points of $A$ there are two whose midpoint belongs to $F$. Then $\tau\ge K^{-5}\alpha$.

Moreover, given any $E\subseteq G$, there are regions $P_1,\ldots,P_r$ with $\lambda(P_i)\le\lambda(P)+r^{12}$ such that
\begin{equation}\label{eq:dense}
d_{P_i}(A)\ge K^{-10},\qquad d_{P_i}(E)\le K^{20}\cdot\frac{d_P(E)+\eps}{\alpha}
\end{equation}
and, for $i<j$ and every $v\in P_j$,
\begin{equation}\label{eq:cross}
\Prob_{u\in P_i}\left[\frac{u+v}{2}\in F\right]\le K^{20}\tau.
\end{equation}
\end{lemma}

The order in~\eqref{eq:cross} matters. Once we have chosen a point $v$ in $P_j$, we have an upper bound on the number of candidates it rules out in each $P_i$ with $i<j$. A bound on the average over $v\in P_j$ would allow all the points selected by induction to be exceptional.

\begin{proof}[Proof of Proposition~\ref{prop:graph}]
For $0\le t\le d$ set $\delta_t=K^{-100\cdot10^t}$, so that $\delta_d=K^{-r}$. We prove by induction on $t$ that $b(H,E)\ge r^t$ whenever there is a region $P$ satisfying
\begin{equation}\label{eq:induction}
\lambda(P)\le(d-t+1)r^{17},\qquad d_P(H)\ge\delta_t^3,\qquad d_P(E)\le\delta_t d_P(H).
\end{equation}
The assertion for $t=0$ follows from $H\ne\varnothing$. Suppose that $t\ge1$ and, for a contradiction, that $b(H,E)<r^t$.

There may be too many labels to apply Lemma~\ref{lem:stability} to each class. We group consecutive labels as follows. Give each label weight equal to the independence number of its class in the original graph on $H$. These weights sum to $b(H,E)$. Starting with one block per label, merge adjacent blocks whenever their combined weight is less than $r^{t-1}$. At the end there are at most $2r$ blocks, since any two consecutive blocks have combined weight at least $r^{t-1}$. Each block is either a single label or has weight less than $r^{t-1}$.

Number the blocks in increasing order and let $A_j$ be the union of the classes in block $j$ and all later blocks. Thus $A_1=H$, and we take $A_{m+1}=\varnothing$ if there are $m$ blocks. Apply Lemma~\ref{lem:stability} to $A_1,\ldots,A_m$ with $\delta=\delta_t$. Write $P$ for the new region and put $\eta=\delta_{t-1}$, so that $\delta_t=\eta^{10}$. We now have
\[
x=d_P(H)\ge\eta^{50},\qquad d_P(E)\le K\eta^{10}x.
\]
Only the region has changed. The graph and the weights are still the original ones.

Choose the \emph{last} $j$ with $d_P(A_j)\ge\eta^4 x$. Put $A=A_j$ and $\alpha=d_P(A)$. By our choice of $j$ and Lemma~\ref{lem:stability}, $A$ is stable on $P$ and
\begin{equation}\label{eq:tail}
d_P(A_{j+1})<\eta^4 x,\qquad \alpha\ge\eta^{54}\ge K^{-9r},\qquad d_P(E)\le K\eta^6\alpha.
\end{equation}
The increase in $\lambda(P)$ is at most $r^{16}$. Even allowing a further $r^{12}$ for Lemma~\ref{lem:regions}, this is within the $r^{17}$ allowed by~\eqref{eq:induction} for the next step. In particular, both lemmas are applied with $\lambda(P)\le r^{19}$.

Suppose first that $\alpha>\eta^2$. The block $L=A\setminus A_{j+1}$ has density at least $\eta^2-\eta^4>\eta^3$, whereas $F=E\cup A_{j+1}$ has density at most $2\eta^4$. The graph on $L$ with forbidden set $F$ is exactly the original graph restricted to $L$, since the labels in $A_{j+1}$ are higher than every label in $L$. As $2\eta^4\le\eta(\eta^2-\eta^4)$, the induction hypothesis gives $b(L,F)\ge r^{t-1}$. Thus the block consists of a single label. Every edge on $A$ now has midpoint in $F$, including edges with both ends in $A_{j+1}$. Since $b(H,E)<K$, Lemma~\ref{lem:regions} gives $2\eta^4\ge K^{-5}\alpha$, which is impossible as $\eta\le K^{-100}$.

It remains to consider $\alpha\le\eta^2$. Take $F=A\cup E$. Every edge on $A$ has midpoint in $F$, and $d_P(F)\le2\alpha$ by~\eqref{eq:tail}. Apply Lemma~\ref{lem:regions} and visit $P_r,\ldots,P_1$ in that order. Let $V$ be the independent set already chosen, initially empty. At each step we may assume $|V|<r^t<K$.

At $P_i$ keep the set
\[
A'=\{u\in(A\cap P_i)\setminus V:(u+v)/2\notin F\text{ for every }v\in V\}.
\]
Put $Z=A\setminus A'$, including all of $A$ outside $P_i$. Each $v\in V$ belongs to a later region. Thus~\eqref{eq:dense}, \eqref{eq:cross} and~\eqref{eq:tail} give
\[
d_{P_i}(E\cup Z)\le K^{20}(K\eta^6+\eps/\alpha)+\frac{K}{|P_i|}+2K^{21}\eta^2\le \tfrac12\eta K^{-10}.
\]
Here we used~\eqref{eq:size}, $K^{-r}\le\eta\le K^{-100}$ and $\eps/\alpha\le K^{-r^2+9r}$. It follows that $d_{P_i}(A')\ge K^{-10}/2>\eta^3$ and $d_{P_i}(E\cup Z)\le\eta d_{P_i}(A')$.

The induction hypothesis applied to $A'$ with forbidden set $E\cup Z$ gives $r^{t-1}$ independent points in $P_i$. Adding $Z$ to $E$ has preserved all old edges on $A'$, and the definition of $A'$ excludes edges to $V$. We may therefore add these points to $V$. The deletions are made afresh at each step, so the regions need not be disjoint. After $r$ steps we have $r^t$ independent points, a contradiction.

Finally take $t=d$, $P=G$ and $E=\varnothing$ in~\eqref{eq:induction}. The trivial character with radius one gives $\lambda(G)=1$, and $d_G(H)\ge1/4$. This proves the proposition.
\end{proof}

\section{Stabilising several densities}
\label{sec:stability}

We use logarithms to detect a change by a fixed proportion even in the sparsest of the sets in Lemma~\ref{lem:stability}.

\begin{proof}[Proof of Lemma~\ref{lem:stability}]
Write $x=d_P(H)$, $\xi=d_P(E)$ and $v_i=d_P(A_i)$. Consider the quantity
\[
\Phi(x,\xi,\mathbf v)=\log\frac1x+\frac{\xi}{\delta x}+\frac1m\sum_{i=1}^m\log\left(1+\frac{v_i}{\delta x}\right).
\]
Initially $\Phi\le5\log(1/\delta)$, since $x\ge\delta^3$, $\xi\le\delta x$ and $v_i\le x$. All terms are nonnegative, so as long as $\Phi$ decreases we have $x\ge\delta^5$ and $\xi\le5\log(1/\delta)\delta x\le K\delta x$.

Suppose that some $A_j$ with $v_j\ge\delta x$ is unstable. Take a refinement witnessing this. Denote the new densities by $x',\xi',v_i'$ and their expectations by $\bar x,\bar\xi,\bar v_i$. Each expectation differs from the corresponding old density by at most $10\eps$. On the probability space of the refinement put
\[
p=\frac{x'}{\bar x},\qquad q_i=\frac{\delta x'+v_i'}{\delta\bar x+\bar v_i}.
\]
These are probability densities. We weight the choice of the new region by $p$, so that the denominator $x'$ cancels from the error term $\xi'/(\delta x')$. For the logarithmic terms we use the identity
\[
1+\frac{v_i'}{\delta x'}=\left(1+\frac{\bar v_i}{\delta\bar x}\right)\frac{q_i}{p}\qquad (x'>0).
\]

Write $D(p\|q)=\E[p\log(p/q)]$ for relative entropy, with zero contribution where $p=0$. Substitution gives
\[
\E\left[p\Phi(x',\xi',\mathbf v')\right]\le\Phi(\bar x,\bar\xi,\bar{\mathbf v})-D(p\|1)-\frac1m\sum_{i=1}^mD(p\|q_i).
\]
We take the integrand on the left to be zero when $x'=0$, which can only decrease the contribution of $\xi'$. Since $x\ge\delta^5$, replacing the old densities by their means changes $\Phi$ by $O(\eps\delta^{-11})=o(1/r)$.

It remains to see that one of the entropy terms is large. Instability gives $\E[|v_j'-v_j|]>10^{-4}v_j$, so
\[
\left\|\frac{v_j'}{\bar v_j}-1\right\|_1\ge \tfrac12\cdot10^{-4}.
\]
Here the norm is with respect to the probability space of the refinement. Since $v_j\ge\delta x$, the density $q_j$ is a convex combination of $p$ and $v_j'/\bar v_j$ with weight at least $1/3$ on the latter. Thus $\|p-1\|_1+3\|q_j-p\|_1\gg1$. By Pinsker's inequality $D(p\|q)\ge\frac12\|p-q\|_1^2$, at least one of $D(p\|1)$ and $D(p\|q_j)$ is bounded below by an absolute positive constant. Since $m\le2r$, some region with $x'>0$ decreases $\Phi$ by at least a constant times $1/r$.

Choose such a region and repeat. Since $\log(1/\delta)\le r\log K=O(r^2)$, the procedure stops after $O(r^3)$ steps. Each step increases $\lambda$ by at most $r^{12}$, giving a total increase of $O(r^{15})\le r^{16}$.
\end{proof}

\section{A correlation estimate}
\label{sec:correlation}

All regions below have $\lambda\le r^{20}$. For regular Bohr sets $B$ and $D$ write $D\prec B$ if $D$ retains all the characters of $B$ and has radius at most $\eps^2$ times that of $B$. In particular $D\subseteq B_{\eps^2}$. By a \emph{shrink} of $B$ we mean such a $D$ with the same characters and radius between $\eps^2\rho/2$ and $\eps^2\rho$, where $\rho$ is the radius of $B$. A shrink always exists by~\cite[Lemma~4.4]{ss} and increases $\lambda$ by $O(\log(1/\eps))=O(r^3)$.

The triangle inequality gives $B_s+B_t\subseteq B_{s+t}$. Regularity gives $|B_{1+10\eps^2}|\le(1+\eps/2)|B|$, so $B$ and $w+B$ lie in a set of size at most $(1+\eps/2)|B|$ whenever $w\in B_{10\eps^2}$. Hence
\begin{equation}\label{eq:shift}
\|\mu_{w+B}-\mu_B\|_1\le\eps\qquad(w\in B_{10\eps^2}).
\end{equation}
We write $2\cdot B=\{2u:u\in B\}$ to distinguish this set from $B_2$. Since doubling is an automorphism of $G$, $2\cdot B$ is a regular Bohr set with the same value of $\lambda$ as $B$.

We use the following consequence of the almost-periodicity theorem of Schoen and Sisask~\cite[Theorem~5.4]{ss}, which builds on the method of Croot and Sisask~\cite{cs}. Suppose that $B$ is a regular Bohr set of rank $h=|\Gamma|$ and $X,Y,S$ are nonempty sets satisfying
\[
|Y+B|\le e^L|Y|,\qquad |X|\le|S|\le e^L|X|,\qquad L\ge1.
\]
Then there is a regular Bohr set $W$ obtained by adding characters to $B$ and possibly decreasing its radius, with $\lambda(W)\le\lambda(B)+O(L^4+\log(2h))$, such that for every $w\in W$,
\begin{equation}\label{eq:period}
\left|\Prob_{x\in X,y\in Y}[x-y+w\in S]-\Prob_{x\in X,y\in Y}[x-y\in S]\right|\le\tfrac14.
\end{equation}
Indeed, apply their theorem to $Y,-X,S$ with auxiliary set $B$ itself and accuracy $1/4$. The probability at $w$ is $(\one_Y*\one_{-X}*\one_S)(w)/(|X||Y|)$ with counting convolution. The theorem adds $O(L^4)$ characters and increases the logarithm of the reciprocal radius by $O(L+\log(2h))$.

\begin{lemma}\label{lem:correlation}
Let $D$ be a regular Bohr set with $\lambda(D)\le 2r^{19}$ and let $U,T\subseteq G$ be nonempty with $|U|\le K^3|T|$. Put
\[
R(v)=\E_{f\in T}[\one_U(f+v)].
\]
Suppose that $R(v)\ge K^{-5}$ for at least $K^{-10r}|D|$ elements $v$ of $D$. Then there are a regular Bohr set $W\prec D$ with $\lambda(W)\le\lambda(D)+r^{10}$ and a point $z\in D_2$ such that
\[
\E_{f\in T}[d_{z+f+W}(U)]\ge K^{-9}.
\]
\end{lemma}

Averaging over $f\in T$ will allow us to control the density of $E$ on the same translate on which $U$ is dense.

\begin{proof}
Take a shrink $D'$ of $D$ and put $p=20r$. For $x\in D$ and $y\in D'$ the distribution of $x-y$ is within $\eps$ of $\mu_D$ by~\eqref{eq:shift}. Thus
\[
\E_{x\in D,y\in D'}[R(x-y)^p]\ge(K^{-10r}-\eps)K^{-5p}\ge K^{-6p}.
\]
Let $S=\{s\in D_{1+\eps^2}:R(s)\ge K^{-7}\}$. We first find $X\subseteq D$ and $Y\subseteq D'$ of relative densities at least $K^{-11p}$ such that
\begin{equation}\label{eq:sift}
\Prob_{x\in X,y\in Y}[x-y\in S]\ge0.99.
\end{equation}
This is the sifting argument of Kelley and Meka~\cite{km}. We give the short proof for our parameters, following Beker~\cite[Lemma~A.3]{beker}.

Choose $u_1,\ldots,u_p\in G$ independently and uniformly. Keep $x\in D$ in $X$ if $x+u_i\in U$ for every $i$, and keep $y\in D'$ in $Y$ if $y+u_i\in T$ for every $i$. Write $a=d_D(X)$, $b=d_{D'}(Y)$ and $\beta=|T|/|G|$. A fixed pair $x,y$ survives with probability $(\beta R(x-y))^p$, so
\[
\E[a]\le(K^3\beta)^p,\qquad \E[b]=\beta^p,\qquad \E[ab]=\beta^p\E_{x\in D,y\in D'}[R(x-y)^p]\ge(\beta K^{-6})^p.
\]
Outcomes with $a<K^{-11p}$ or $b<K^{-11p}$ contribute at most $K^{-11p}(\E[a]+\E[b])\le2(\beta K^{-8})^p$ to $\E[ab]$. Pairs with $x-y\notin S$ contribute at most $(\beta K^{-7})^p$, since $D-D'\subseteq D_{1+\eps^2}$. This is less than one hundredth of the contribution from outcomes meeting both density requirements. Hence some such outcome satisfies~\eqref{eq:sift}.

For some $y\in Y$ we have $|X\cap(y+S)|\ge0.99|X|$. Replace $X$ by this intersection, so $|X|\le|S|$ and the probability in~\eqref{eq:sift} is still at least $0.98$. Let $B$ be a shrink of $D'$. We have $|Y+B|\le2|D'|$ and $|S|\le2|D|$, so we may apply~\eqref{eq:period} with $L=O(r^2)$. It gives $W\prec D$ with $\lambda(W)\le\lambda(D)+O(r^8)\le\lambda(D)+r^{10}$ and
\[
\Prob_{x\in X,y\in Y}[x-y+w\in S]\ge0.98-\tfrac14>\tfrac12\qquad(w\in W).
\]
Averaging over $w$ and then fixing a difference $z=x-y\in D_2$, we obtain
\[
\E_{f\in T}[d_{z+f+W}(U)]=\E_{w\in W}[R(z+w)]\ge\tfrac12K^{-7}\ge K^{-9}.\qedhere
\]
\end{proof}

\section{Choosing the regions}
\label{sec:regions}

The midpoint of $o+2y$ and $o+2u$ is $o+y+u$. We will choose a common origin $o$ and work with the parameters $y$ for which $o+2y\in A$. At each step we discard parameters that give too many forbidden midpoints with an earlier region. Stability ensures that many parameters remain, and Lemma~\ref{lem:correlation} finds a translate on which they are dense.

\begin{proof}[Proof of Lemma~\ref{lem:regions}]
Write $P=a+B$ and take successive shrinks $C\prec B$ and $W_0\prec C$. For $o\in P$ put
\[
X=\{y\in C:o+2y\in A\},\qquad g(y)=\E_{u\in C}[\one_F(o+y+u)].
\]
We first choose $o$ so that
\begin{equation}\label{eq:origin}
\E_{y\in C}[g(y)]\le100(\tau+\eps),\qquad d_{o+2\cdot C}(E)\le100(d_P(E)+\eps)
\end{equation}
and, for every regular $L\prec C$ with $\lambda(L)\le\lambda(P)+r^{12}$,
\begin{equation}\label{eq:uniform}
\E_{y\in C}\left[|d_{o+2y+2\cdot L}(A)-\alpha|\right]\le\alpha/50.
\end{equation}

Take $o$ uniform on $P$. By~\eqref{eq:shift} and Markov's inequality each bound in~\eqref{eq:origin} fails with probability at most $1/100$. To obtain~\eqref{eq:uniform} simultaneously for all $L$, choose for each $o$ a set $L=L(o)$ maximising the left hand side. Such a choice exists since $G$ has only finitely many subsets. Take $y$ uniform on $C$, independently of $o$. We claim that $o+2y+2\cdot L(o)$ is a refinement of $P$. Indeed, conditional on $o$, adding a uniform point of $L(o)$ to $y$ changes its law by at most $\eps$ in $\ell^1$. Also, for fixed $y$, translating $o$ by $2y$ changes its law by at most $\eps$. Both estimates follow from~\eqref{eq:shift}. The expected maximum is therefore at most $10^{-4}\alpha$ by stability. Another application of Markov's inequality gives the desired choice of $o$.

With this $o$ fixed, we construct the regions in order, writing
\[
P_i=o+2b_i+2\cdot W_i,\qquad W_i\prec W_{i-1},\qquad g(b_i)\le2K^2(\tau+\eps).
\]
Each step will increase $\lambda(W_i)$ over $\lambda(W_{i-1})$ by at most $r^{10}$. Thus even after $r$ steps and the auxiliary shrinks the total increase is at most $r^{11}+O(r^3)<r^{12}$.

Suppose that $P_1,\ldots,P_{j-1}$ have been chosen and put $D=W_{j-1}$. For $i<j$ let
\[
g_i(y)=\E_{w\in W_i}[\one_F(o+b_i+y+w)].
\]
This is exactly the fraction of $P_i$ whose midpoint with $o+2y$ belongs to $F$. By~\eqref{eq:shift}, $\E_{y\in C}[g_i(y)]\le g(b_i)+\eps$. Keep the set
\[
U=\{y\in X:g(y)\le K^2(\tau+\eps),\quad g_i(y)\le K^6(\tau+\eps)\text{ for all }i<j\}.
\]
We claim that
\begin{equation}\label{eq:survive}
\tfrac12\alpha|C|\le |U|\le2\alpha|C|.
\end{equation}

By~\eqref{eq:origin} and the bounds on $g(b_i)$, Markov's inequality shows that even with the thresholds halved, the inequalities defining $U$ fail on only an $O(K^{-2})$ fraction of $C$. This fraction could be much larger than $\alpha$. To see why it costs us little of $X$, take a shrink $L$ of $D$ and choose $y\in C$ and $w\in L$ uniformly. Each of $g,g_1,\ldots,g_{j-1}$ changes by at most $\eps$ under translation by $w$, by~\eqref{eq:shift} and nesting. Thus whenever $y$ satisfies the halved inequalities, $y+w$ satisfies the original ones.

Conditional on $y$, the probability that $o+2(y+w)\in A$ is $d_{o+2y+2\cdot L}(A)$. By~\eqref{eq:uniform} its average absolute difference from $\alpha$ is at most $\alpha/50$. For the lower bound we count only $y$ passing the halved tests. For the upper bound we ignore the tests. Replacing $y+w$ by a uniform point of $C$ costs at most $\eps$ by~\eqref{eq:shift}, so
\[
\alpha(1-O(K^{-2}))-\alpha/50-\eps\le |U|/|C|\le\alpha+\alpha/50+\eps,
\]
which proves~\eqref{eq:survive}.

We now use the hypothesis about pairs in $A$. At least $\alpha|C|/4$ elements $y\in U$ satisfy
\begin{equation}\label{eq:degree}
|\{u\in U:o+y+u\in F\}|\ge \alpha|C|/(10K).
\end{equation}
Otherwise there would be more than $\alpha|C|/4$ elements failing~\eqref{eq:degree}. From these we could greedily choose $K+1$ elements with no forbidden pair, since each choice excludes at most $1+\alpha|C|/(10K)$ elements and $K+\alpha|C|/10<\alpha|C|/4$ by~\eqref{eq:size}. Their images under $y\mapsto o+2y$ would contradict the hypothesis. For any $y\in U$ satisfying~\eqref{eq:degree} we have $\alpha/(10K)\le g(y)\le K^2(\tau+\eps)$. This already proves $\tau\ge K^{-5}\alpha$.

For $y_0$ uniform on $C$, adding any $v\in D$ changes its law by at most $\eps$. Averaging over $v$ gives a choice of $y_0\in C$ for which at least $\alpha|D|/8$ shifts $v\in D$ give a point $y_0+v\in U$ satisfying~\eqref{eq:degree}. Put
\[
T=\{f\in C:o+y_0+f\in F\}.
\]
For each such $v$ we have
\[
\frac{\alpha|C|}{20K}\le |T\cap(U+v)|\le |T|=g(y_0)|C|\le 3K^2\alpha|C|.
\]
Indeed, each $u$ counted in~\eqref{eq:degree} for $y=y_0+v$ gives $u+v\in T$ unless $u+v$ leaves $C$. At most $\eps|C|$ points do so, and $|g(y_0)-g(y_0+v)|\le\eps$ by~\eqref{eq:shift}. The upper bound follows from $y_0+v\in U$ and $\tau\le2\alpha$.

Thus $|U|\le K^3|T|$ and $\E_{f\in T}[\one_U(f-v)]\ge K^{-5}$ for at least $\alpha|D|/8\ge K^{-10r}|D|$ choices of $v\in D$. As $D=-D$, Lemma~\ref{lem:correlation} gives $W_j\prec D$ and $z\in D_2$. Taking $b=z+f$ for a uniform $f\in T$, we have
\[
\E_b[d_{b+W_j}(U)]\ge K^{-9},\qquad \E_b[d_{o+2b+2\cdot W_j}(E)]\le\frac{|C|}{|T|}\big(d_{o+2\cdot C}(E)+\eps\big).
\]
For the second inequality, enlarge the sum over $T$ to one over $C$. For each $w\in W_j$ we have $z+w\in D_3\subseteq C_{3\eps^2}$, so we may apply~\eqref{eq:shift} on $C$.

By~\eqref{eq:origin} and the lower bound on $|T|$, the probability of violating the bound on $E$ in~\eqref{eq:dense} is $O(K^{-19})$. Since densities are at most one, some $b_j=b$ satisfies that bound and $d_{b_j+W_j}(U)\ge K^{-10}$. As $U\subseteq X$, this gives the required density of $A$ in $P_j$.

Finally, $b_j+W_j$ meets $U$, and any two points of $b_j+W_j$ differ by an element of $D_{2\eps^2}$. By~\eqref{eq:shift} all the functions $g,g_1,\ldots,g_{j-1}$ vary by at most $\eps$ on this translate. In particular $g(b_j)\le2K^2(\tau+\eps)$, and throughout the translate we have $g_i\le2K^6(\tau+\eps)\le K^{20}\tau$ for every $i<j$. This gives~\eqref{eq:cross} and completes the construction.
\end{proof}


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{0.28\baselineskip}
\setlength{\parskip}{0pt}
\setlength{\parsep}{0pt}

\bibitem{erdos} P. Erd\H{o}s, \href{https://users.renyi.hu/~p_erdos/1965-02.pdf}{Extremal problems in number theory}, in \emph{Proc. Sympos. Pure Math.}, Vol.~VIII, Amer. Math. Soc., Providence, RI, 1965, 181--189.

\bibitem{choi} S. L. G. Choi, \href{https://doi.org/10.1112/plms/s3-23.4.629}{On a combinatorial problem in number theory}, \emph{Proc. London Math. Soc.} (3) \textbf{23} (1971), 629--642.

\bibitem{bss} A. Baltz, T. Schoen and A. Srivastav, \href{https://doi.org/10.4064/cm-86-2-171-176}{Probabilistic construction of small strongly sum-free sets via large Sidon sets}, \emph{Colloq. Math.} \textbf{86} (2000), 171--176.

\bibitem{ruzsa} I. Z. Ruzsa, \href{https://doi.org/10.1007/s11139-005-0826-4}{Sum-avoiding subsets}, \emph{Ramanujan J.} \textbf{9} (2005), 77--82.

\bibitem{ssv} B. Sudakov, E. Szemer\'edi and V. H. Vu, \href{https://doi.org/10.1215/S0012-7094-04-12915-X}{On a question of Erd\H{o}s and Moser}, \emph{Duke Math. J.} \textbf{129} (2005), 129--155.

\bibitem{dousse} J. Dousse, \href{https://doi.org/10.1017/S0305004113000327}{On a generalisation of Roth's theorem for arithmetic progressions and applications to sum-free subsets}, \emph{Math. Proc. Cambridge Philos. Soc.} \textbf{155} (2013), 331--341.

\bibitem{shao} X. Shao, \href{https://doi.org/10.1093/imrn/rnu004}{Finding linear patterns of complexity one}, \emph{Int. Math. Res. Not. IMRN} \textbf{2015} (2015), 2311--2327.

\bibitem{sanders} T. Sanders, \href{https://arxiv.org/abs/1804.03356}{The Erd\H{o}s--Moser sum-free set problem}, \emph{Canad. J. Math.} \textbf{73} (2021), 63--107.

\bibitem{km} Z. Kelley and R. Meka, \href{https://doi.org/10.1109/FOCS57990.2023.00059}{Strong bounds for 3-progressions}, in \emph{Proc. 64th IEEE Symposium on Foundations of Computer Science}, 2023, 933--973.

\bibitem{beker} A. Beker, The Erd\H{o}s--Moser sum-free set problem via improved bounds for $k$-configurations, \arxivref{2501.10203}, 2025, revised 2026.

\bibitem{zhi} Y. Zhi, Branch-sensitive density increments for $k$-configurations, \arxivref{2610.03750}, 2026.

\bibitem{green} B. Green, \greenpaper, manuscript, January 2026 version.

\bibitem{ss} T. Schoen and O. Sisask, \href{https://arxiv.org/abs/1408.2568v1}{Roth's theorem for four variables and additive structures in sums of sparse sets}, \emph{Forum Math. Sigma} \textbf{4} (2016), e5.

\bibitem{cs} E. Croot and O. Sisask, \href{https://doi.org/10.1007/s00039-010-0101-8}{A probabilistic technique for finding almost-periods of convolutions}, \emph{Geom. Funct. Anal.} \textbf{20} (2010), 1367--1396.
\end{thebibliography}
\end{document}